\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Vanishing Hochschild Homology and an Infinite Grothendieck Group},pdfauthor={Sayed Barez},
  pdfsubject={Admissible subcategories, algebraic cycles and integral K-theory}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\allowdisplaybreaks[2]
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\HH}{\mathrm{HH}}
\newcommand{\D}{\mathrm D^{\mathrm b}}
\newcommand{\A}{\mathcal A}
\newcommand{\R}{\mathcal R}
\newcommand{\Tor}{\mathrm{tors}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Pic}{\operatorname{Pic}}
\title{Vanishing Hochschild Homology and\\an Infinite Grothendieck Group}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We construct an admissible subcategory $\mathcal R$ of the bounded derived category of a smooth complex projective fourfold with $HH_*(\mathcal R)=0$ and $K_0(\mathcal R)\cong\bigoplus_{n\ge1}\mathbb Z/3$. This gives a negative answer to the finiteness part of Sosna's Question 1. The category is the exterior product of a quasiphantom on a surface isogenous to a product with the derived category of a Kummer K3 surface. Specialization to a reducible fiber detects infinitely many independent classes modulo three. An integral decomposition of three times the surface diagonal bounds the exponent. Dimension four is minimal for an admissible realization of this category. Varying the surface gives a continuum of pairwise inequivalent complex-linear enhanced categories.
\end{abstract}

\section{Introduction}\label{sec:intro}

For a smooth projective complex variety $X$ write $\D(X)$ for the bounded
derived category of coherent sheaves with its usual enhancement.
Sosna \cite[Question~1]{sos} asked whether an admissible subcategory
of $\D(X)$ with vanishing Hochschild homology must have finite
Grothendieck group, or at least a torsion Grothendieck group.
We answer the finiteness question by an example in which every
nonzero element of the group has order three.

\begin{thm}\label{th:main}
There exist a smooth complex projective surface $S$ with $p_g=q=0$,
a Kummer K3 surface $B$, and an admissible subcategory
$\A\subset\D(S)$ with $\HH_*(\A)=0$ and $K_0(\A)\simeq(\Z/3)^5$
such that the admissible subcategory
\[
             \R=\A\boxtimes\D(B)\subset\D(S\times B)
\]
satisfies
\begin{equation}\label{eq:main}
         \HH_*(\R)=0,\qquad
         K_0(\R)\cong\bigoplus_{n=1}^{\infty}\Z/3 .
\end{equation}
The exterior product $K_0(\A)\otimes K_0(B)\to K_0(\R)$ has finite
image and infinite cokernel.
\end{thm}

Here $\boxtimes$ denotes the idempotent-complete exterior product of
admissible categories. The factor $\A$ is a quasiphantom in the usual
sense of vanishing Hochschild homology and finite Grothendieck group.
The example leaves the torsion part of Sosna's question open. It also
distinguishes integral finiteness from vanishing of a rational
$K$-motive, a distinction relevant to the study of phantom categories
\cite{mat}.

\subsection{Construction and proof}

We take $S=(C\times D)/G$ with $G=(\Z/3)^2$. The inertia groups of
one curve use two lines of $G$, and those of the other use the
remaining two. Lee's exceptional collection on such a surface
\cite[Theorem~3.2]{lee} supplies $\A$. The partition of the four
lines enters both bounds on $K_0(\R)$.

For the lower bound we degenerate $C$ so that its two inertia groups
occur on different components. One side of the special fiber maps to
$Y\times B$ for a genus-two curve $Y$, and the intersection of the
components maps by an \'etale triple cover $\pi:D\to Y$ on the curve
factor. The obstruction to moving a class across this intersection is
measured by a quotient of $\CH^2(Y\times B)$ by pushforwards from
$D\times B$. Sections~\ref{sec:curves}--\ref{sec:large} use a degree-two
map to an elliptic isogeny and a theorem of Diaz \cite{diaz} to prove
that the quotient remains infinite after reduction modulo three and
removal of torsion from the source group. Section~\ref{sec:sp} constructs
a surjection onto it directly from $K_0(S\times B)$.

For the upper bound, each of the four lines gives a rational quotient
of $S$. The sum of the corresponding graph relations factors three
times the diagonal through rational surfaces. In
Section~\ref{sec:diag} we pass from the resulting bound on Chow torsion
to an exponent bound in $K$-theory. Section~\ref{sec:extract} proves
Theorem~\ref{th:main} and the minimal dimension assertion.
Section~\ref{sec:variation} treats variation of the enhanced category.

All Chow groups have integral coefficients unless indicated otherwise.
For an abelian group $M$ write $M/3=M/3M$, let $M[3]$ denote its
subgroup killed by three, and write $M_{\Tor}$ for its torsion subgroup.

\section{Two covers of the projective line}\label{sec:curves}

Identify $G$ with $\F_3^2$ in additive notation and fix a primitive
cube root of unity $\zeta$. A generator rotating a coordinate acts
by multiplying it by $\zeta$. Put
\[
 H=\langle(1,-1)\rangle,\qquad J=\langle(1,1)\rangle .
\]
The equations below for covers of a projective line specify their
smooth projective normalizations.

Let $\lambda\in\C\setminus\{0,1,-1\}$. Define the $G$-cover $D$ by
\begin{equation}\label{eq:D}
          a^3=\frac{u-1}{u+1},\qquad b^3=\frac{u-\lambda}{u+\lambda},
\end{equation}
where the two coordinate directions rotate $a$ and $b$ respectively. Disjoint simple zeros
and poles ensure independence of the two cube classes. The four inertia groups are the
coordinate lines, each used twice. Riemann--Hurwitz gives
$2g(D)-2=-18+4\cdot 3\cdot 2=6$.
In particular $g(D)=4$, $H$ acts freely, and $Y=D/H$ has genus two. Write $\pi:D\to Y$ for
this cyclic \'etale cover.

For a parameter $t$ chosen later define $C$ by
\begin{equation}\label{eq:C}
          xy=t,\qquad c^3=\frac{x-1}{x+1},\qquad
                            d^3=\frac{y-1}{y+1}.
\end{equation}
The chosen generators of $H$ and $J$ rotate $c$ and $d$ respectively. For $t\ne0,\pm1$ the
branch values on the $x$-line are $1,-1,t,-t$. Again the curve is connected of genus four.
On $C\times D$ the diagonal $G$-action is free. Set
\[
                     S=(C\times D)/G.
\]
Both quotient curves are lines. Hence $q(S)=0$ by invariants on one-forms, and
$\chi(\mathcal O_S)=(1-g(C))(1-g(D))/9=1$.
Thus $p_g(S)=0$. This is an unmixed surface isogenous to a higher product of the precise
type of Lee \cite[Theorem 3.2]{lee}. The action is faithful on both factors. The \'etale
product cover gives $e(S)=4$ and $b_2(S)=2$.

\section{From a triple cover to a degree-three isogeny}\label{sec:ell}

We require a quotient diagram in which pushforward along $\pi$ induces
pushforward along an elliptic isogeny. The target elliptic curve must
vary in moduli.

\begin{lem}\label{lem:ell}
There is a commutative diagram of smooth projective curves
\[
\begin{array}{ccc}
 D &\xrightarrow{\ \pi\ } &Y\\
 {\scriptstyle r}\big\downarrow && \big\downarrow{\scriptstyle s}\\
 E' &\xrightarrow{\ \alpha\ } & E
\end{array}
\]
where the vertical maps have degree two, the bottom arrow is a degree-three isogeny after
origins are chosen, and $j(E)$ is nonconstant in $\lambda$.
\end{lem}
\begin{proof}
The involution
\[
             \nu:(u,a,b)\longmapsto(-\lambda/u,-1/b,-1/a)
\]
preserves \eqref{eq:D} and commutes with $H$. It induces
$(u,w)\mapsto(-\lambda/u,1/w)$ on $Y$, with $w=ab$. A fixed point
lies over one of the two values $u^2=-\lambda$. At each such $u$ the
product of the right sides in \eqref{eq:D} is $-1$. The condition
$ab=-1$ selects exactly three fixed points on $D$ and one on $Y$.
Thus the two involutions have six and two fixed points, respectively.
Riemann--Hurwitz gives genus one for $E'=D/\langle\nu\rangle$
and $E=Y/\langle\nu\rangle$. The induced degree-three map is
\'etale and becomes an isogeny by choosing compatible origins.

For nonconstancy, put $z=w^3$. The equation
\[
         (1-z)(u^2+\lambda)=(1+z)(1+\lambda)u
\]
gives a hyperelliptic model of $Y$ with
\[
 v=\frac{2(1-z)u-(1+z)(1+\lambda)}{1-\lambda},
 \qquad v^2=w^6+\beta w^3+1,\qquad
 \beta=\frac{2(1+6\lambda+\lambda^2)}{(1-\lambda)^2}.
\]
One has $\nu(v)=-v/w^3$. Taking invariants $X=w+1/w$ and $V=v(w-1)/w^2$ yields
\[
                      V^2=(X-2)(X^3-3X+\beta).
\]
These generate the fixed field since $w$ satisfies $w^2-Xw+1=0$
and together with $V$ recovers $v$. As $\lambda\to0$ we have $\beta\to2$
and $X^3-3X+2=(X-1)^2(X+2)$. Exactly two branch points coalesce while
the other two approach $-2$ and $2$. The cross-ratio approaches
$0$, $1$ or $\infty$, so the elliptic $j$-invariant has a pole.
\end{proof}

\section{An infinite quotient of a Chow group}\label{sec:large}

Choose elliptic curves $E_2,E_3$, put $P=E_2\times E_3$, and let $B$
be the Kummer surface obtained by blowing up $P[2]$ and dividing by
simultaneous inversion. Inversion negates the normal coordinate to each
exceptional line, so the quotient is smooth. The invariant two-form
descends without zeros and there are no invariant one-forms.
Thus $B$ is a K3 surface.

The Chow groups of $B$ are torsion-free. Indeed $\Pic(B)$ embeds
in the torsion-free integral second cohomology since $q(B)=0$, and
degree-zero zero-cycles have no torsion by Roitman's theorem \cite{roit}.
We also use that degree-zero zero-cycles on a connected smooth
projective complex variety form a divisible group, by joining points
on curves and using divisibility of their Jacobians.

For a curve $F$ write $M_F=\CH^2(F\times B)$. For a morphism of
curves we denote its product with the identity of $B$ by the same symbol.

\begin{lem}\label{lem:large}
One can choose $\lambda,E_2,E_3$ so that the group
\begin{equation}\label{eq:U}
       U=M_Y/(\pi_*M_D+3M_Y+(M_Y)_{\Tor})
\end{equation}
is infinite.
\end{lem}
\begin{proof}
Choose the triple $E,E_2,E_3$ very general, with algebraically independent
$j$-invariants over $\overline{\Q}$. This is possible by
Lemma~\ref{lem:ell}. Theorem~1.1 of Diaz \cite{diaz}, for three curves,
codimension two and the prime three, gives
$\CH^2(E\times E_2\times E_3)/3$ infinite.

\medskip
\noindent\emph{Passage to the Kummer surface.}
On any elliptic factor $F$ the correspondence
$\Delta_F+\Gamma_{-1}$ is linearly equivalent to
on $F\times F$. This follows by pulling back the diagonal of
$\PP^1\times\PP^1$ along the product of the degree-two quotient maps.
For the triple of elliptic curves, each axis correspondence acts through
either zero-cycles or divisors of the complementary surface. Both
groups are finite modulo three by divisibility of the degree-zero
or algebraically trivial subgroup and finite generation of the
N\'eron--Severi group.

Consequently on the Chow group of curves modulo three, each individual
inversion differs from minus the identity by an operator of finite
rank. Simultaneous inversion on $P$ differs from the identity by an
operator of finite rank, so its fixed subspace is infinite-dimensional.
Pullback to $E\times\operatorname{Bl}_{P[2]}P$ is injective and
equivariant. For the degree-two quotient to $E\times B$, pullback
after pushforward is the sum of the identity and the involution.
It acts by two on the invariant subspace and two is invertible modulo
three. Hence $M_E/3$ is infinite.

\medskip
\noindent\emph{The elliptic pushforward.}
Let $\widehat\alpha:E\to E'$ be the dual isogeny. We claim that the
cokernels of
\[
 M_{E'}/3\xrightarrow{\ \alpha_*\ } M_E/3,\qquad
 M_E/3\xrightarrow{\ \widehat\alpha_*\ } M_{E'}/3
\]
are isomorphic as abstract groups. The moduli curve of cyclic
degree-three isogenies is irreducible, as seen from its complex
uniformization by the upper half-plane modulo $\Gamma_0(3)$.
Both maps to the source and target $j$-lines are dominant and
generically finite. The two orientations of our isogeny, each together
with $E_2,E_3$, therefore give geometric generic points of the same
irreducible product of this moduli curve with two $j$-lines over
$\overline{\Q}$. The two embeddings of its function field into $\C$
are related by an automorphism of $\C$ over $\overline{\Q}$, by
extending transcendence bases. Transport by this automorphism,
followed by isomorphisms of the curves, identifies the two pushforward
maps. It also transports the product and its Kummer construction.

The graph of $[3]$ on $E\times E$ has class modulo algebraic equivalence
\[
      3\Delta_E+6(\{0\}\times E)-2(E\times\{0\}).
\]
Indeed subtracting three diagonals cancels the homomorphism on the
Jacobian. Intersecting with the two axes gives the remaining coefficients.
The algebraically trivial divisor error vanishes modulo three by
divisibility. On $M_E/3$ the only surviving term factors through
$\CH^1(B)/3$, a finite group. Thus
$\alpha_*\widehat\alpha_*=[3]_*$ has finite image in the
infinite-dimensional space $M_E/3$. If both maps had finite cokernel
then so would their composite. The symmetry just proved shows that
$\alpha_*$ has infinite cokernel.

\medskip
\noindent\emph{Passage to the curve $Y$.}
Since $s_*s^*=2$, the map $s_*:M_Y/3\to M_E/3$ is surjective.
The identity $s_*\pi_*=\alpha_*r_*$ then gives a surjection
\[
 M_Y/(\pi_*M_D+3M_Y)\longrightarrow M_E/(\alpha_* M_{E'}+3M_E).
\]
It remains to bound the image of torsion on the left. By the
codimension-two torsion theorem of Bloch and Merkurjev--Suslin
\cite[Introduction]{ms}, the $3$-primary torsion of $M_Y$ injects into
$H^3_{\mathrm{\acute et}}(Y\times B,\Q_3/\Z_3(2))$. The latter has
finite subgroup killed by three by finite-coefficient comparison, so
$M_Y[3]$ is finite. Every finitely generated subgroup of the
$3$-primary torsion is a finite abelian $3$-group of rank at most
$\dim_{\F_3}M_Y[3]$. Its image in the quotient modulo three has the
same uniform rank bound. Thus the image of the entire $3$-primary
torsion is finite. Torsion of order prime to three maps to zero.
\end{proof}

\section{Specialization in coherent \texorpdfstring{$K$}{K}-theory}\label{sec:sp}

Choose a countable algebraically closed subfield $k_0\subset\C$
over which $D,B$, the actions and the isogeny diagram are defined.
Choose $t$ transcendental over $k_0$, extend it to a transcendence
basis of $\C/k_0$, and let $k$ be the algebraic closure in $\C$ of
the field generated over $k_0$ by all other basis elements. Then
$\C$ is an algebraic closure of $k(t)$. Choose a place over $t=0$.
The residue field is $k$. For a constant variety, we extend classes
on the special fiber back to $\C$ after specialization.
Put $X=S\times B$.

For any noetherian scheme $W$ let $G_0(W)$ denote the Grothendieck group of coherent
sheaves, with proper pushforward given by the alternating sum of higher direct images. On
smooth varieties it agrees with $K_0$. We use the following elementary form of
specialization.

\begin{lem}\label{lem:special}
Let $\mathcal X$ be projective and flat over the chosen local base curve at zero. There is
an additive specialization from $G_0$ of its geometric generic fiber to $G_0$ of the
special fiber. Use the base change of the original model at every finite extension.
Specialization commutes with proper pushforward between flat models and with multiplication
by classes of perfect complexes extending over the models.
\end{lem}
\begin{proof}
First work over one discrete valuation ring. By localization, a generic class lifts to
$G_0$ of the model, and two lifts differ by an image from the special fiber. Apply derived
restriction to the fiber, computed by the two-term complex for multiplication by the
uniformizer. On a sheaf pushed from the fiber its two terms cancel in the Grothendieck
group. Hence restriction is independent of the lift. A flat sheaf specializes to its actual
fiber. The projection formula for the Cartier fiber, or proper pushforward of the
uniformizer complex, gives the pushforward assertion. For multiplication use derived tensor
product with the extending perfect complex.

Under a further finite extension the local ring extension is flat. A coherent sheaf on the
model modulo its uniformizer-power torsion is flat over the base and has the same generic
restriction. Its pullback specializes to the same fiber after residue extension.
Equivalently derived fiber restriction is compatible with this flat base change. The new
uniformizer is used at the new level. Thus no ramification index appears. All sheaves and
finite relations on the geometric generic fiber descend to some finite extension. Passing
to the limit proves the lemma. These arguments use the ordinary localization and
d\'evissage properties of coherent $G$-theory \cite{quillen}.
\end{proof}

\subsection{The two components of the special fiber}
Take the projective closure of $xy=t$ in $\PP^1_x\times\PP^1_y$, with the two cyclic covers
of \eqref{eq:C} pulled back from the respective lines. The branch sections are disjoint
near zero and the covers are \'etale over the crossing $x=y=0$. Both cube equations there
have right side $-1$. Over $y=0$ there are three copies of a rational curve with stabilizer
$H$, and over $x=0$ there are three with stabilizer $J$. The nine nodes form a free
transitive $G$-set. The total family is flat and projective, also directly visible by
finite flat base change of the two maps of lines. After taking the product with $D\times
B$, the diagonal action is free, since the only possible nontrivial stabilizers from the
first factor are $H$ and $J$. The finite quotient is a flat projective model with special
fiber
\[
          X_0=L\cup R,\qquad I=L\cap R\simeq D\times B .
\]
The component $L$ comes from $y=0$. Choosing one of the three
rational curves above it identifies $L$ with the quotient of
$\PP^1\times D\times B$ by $H$. Projection gives a proper morphism
\[
                   \ell:L\longrightarrow Y\times B
\]
whose restriction to $I$ is $\pi\times 1_B$ under the identification
obtained by choosing a node on this component. A fixed point of $H$
on this rational curve gives a section of $\ell$.

\subsection{A homomorphism to the norm quotient}

\begin{prop}\label{prop:psi}
For each such $k$ there is a surjective homomorphism
\[
                         \Psi_k:K_0(X)\longrightarrow U .
\]
\end{prop}
\begin{proof}
On $K_0(Y\times B)$ take the additive integral operation
\[
                      \theta(v)=c_1(v)^2-2c_2(v).
\]
It equals $2\ch_2(v)$ rationally. Compose with base extension if working over $k$ and then
with reduction to $U$. This composite kills pushforward of every class from $D\times B$.
Indeed $\pi$ is finite \'etale, so Grothendieck--Riemann--Roch gives
$\theta(\pi_*v)=\pi_*\theta(v)$ in rational Chow. The integral difference is torsion, which
is why we removed all torsion in \eqref{eq:U}.

For a coherent class on $X_0$ we push its $L$ contribution forward
by $\ell$ and apply $\theta$ followed by the map to $U$. We assign
zero to its $R$ contribution. The two rules agree on $I$ because
$\ell|_I=\pi\times1_B$. To see why this suffices, consider the sequence
\[
 G_0(I)\longrightarrow G_0(L)\oplus G_0(R)
                \longrightarrow G_0(X_0)\longrightarrow 0
\]
with opposite signs on the first map. It is exact by localization on
$L$ along $I$ and on $X_0$ along $R$. Both open complements are
$L\setminus I$. In detail, a class on $X_0$ first lifts on this
open to a class on $L$, leaving a class supported on $R$. For a
relation between the two component classes, restriction to the open
shows that the $L$ class comes from $I$. Subtract the corresponding
pair. The remaining $R$ class maps to zero in $G_0(X_0)$ and hence
is a boundary from $G_1(L\setminus I)$. By naturality for the proper
map $L\hookrightarrow X_0$ this boundary comes from the corresponding
boundary in $G_0(I)$, whose image in $G_0(L)$ is zero. This proves
exactness including the boundary term.

Compose this map with the specialization of Lemma~\ref{lem:special}.
To prove surjectivity, choose on $C$ the point $x=1$, $c=0$ with
a root of $d^3=(t-1)/(t+1)$. Its stabilizer is $H$, so its orbit
gives a closed embedding $Y\times B\hookrightarrow X$. After a finite
extension the chosen root extends over the local base and specializes
to a cube root of $-1$. The point lies away from the crossing.
Its orbit therefore extends the embedding to a family specializing
to a section of $\ell$. For every integral curve $W$ on $Y\times B$
defined over $k$, push its structure sheaf forward along the generic
embedding. Its image under $\Psi_k$ is
\[
                      \theta([\mathcal O_W])=2[W]\quad\text{in } U,
\]
by Riemann--Roch without denominators \cite[\S15.3]{fulton}.
Every integral curve on the complex fiber is algebraically equivalent
to a cycle defined over $k$. Indeed, the connected component of its
Hilbert point is the base change of a component over the algebraically
closed field $k$. Join the given point to a $k$-point by a chain of
curves in the projective parameter space and use the flat universal
family \cite{acv}. Algebraically trivial cycles are divisible, as they
come from degree-zero divisors on curves. Thus the difference vanishes
modulo three. Since multiplication by two is invertible on $U$, this
proves surjectivity.
\end{proof}

\section{Three times the diagonal}\label{sec:diag}

We next control the exponent of torsion on the smooth fourfold.
We begin with a correspondence identity on its surface factor.

\begin{lem}\label{lem:diag}
In integral Chow correspondences $3\Delta_S$ factors through a finite direct sum of smooth rational surfaces.
\end{lem}
\begin{proof}
The residual group $(G\times G)/G_{\mathrm{diag}}\simeq G$ acts faithfully on $S$. For a line $L_0\subset G$,
\[
        S/L_0 \simeq ((C/L_0)\times(D/L_0))/(G/L_0).
\]
Indeed the subgroup of $G\times G$ above $L_0$ is generated by the diagonal and the two
separate copies of $L_0$. One of the curves $C/L_0,D/L_0$ is rational. For a coordinate
line it is the second, and for $H$ or $J$ it is the first, by the explicit two-point cyclic
covers in \eqref{eq:D} and \eqref{eq:C}. The remaining cyclic group acts on this rational
curve by automorphisms with a common fixed point. Project to the quotient of the other
curve, a line. The generic fiber is a form of the projective line with a rational point, by
descent of this fixed point on the free locus of the other cover. Thus $S/L_0$ is rational.
The full quotient $S/G$ is a product of two lines.

For $L_0$ a line or all of $G$ let $T_{L_0}$ be a smooth projective resolution of the
corresponding normal surface quotient, isomorphic over its smooth locus. Let $\Gamma_{L_0}$
denote the graph closure of the rational map $S\dashrightarrow T_{L_0}$. We have the
identity
\[
 {}^t\Gamma_{L_0}\circ\Gamma_{L_0}
                  =\sum_{g\in L_0}[\Gamma_g]\quad\text{in }\CH^2(S\times S).
\]
The composition has support in $S\times_{S/L_0}S$, which is finite over $S$. Over the free
smooth locus the graph components have multiplicity one. The part lying over the complement
has dimension at most one, so it carries no extra two-cycle. This support argument also
handles the exceptional locus of the resolution.

Each nonidentity element of $G$ belongs to exactly one of the four lines. The identity belongs to all four. Hence
\begin{equation}\label{eq:factor}
 3\Delta_S=\sum_{\dim L_0=1}{}^t\Gamma_{L_0}\circ\Gamma_{L_0}
                     -{}^t\Gamma_G\circ\Gamma_G ,
\end{equation}
as asserted.
\end{proof}

For each rational surface $T_{L_0}$ its product with $B$ has torsion-free
Chow groups generated by exterior products. Indeed a blowup of the plane
at successively chosen points dominates $T_{L_0}$ birationally.
The assertion for that blowup follows from the projective bundle and
smooth blowup formulas \cite[\S6.7]{fulton}. Proper pushforward after
pullback under the birational morphism is the identity, and the
pushforward preserves exterior products. Applying \eqref{eq:factor}
times the identity of $B$ therefore gives
\begin{equation}\label{eq:kill}
                       3\,\CH^i(X)_{\Tor}=0\quad\text{for all }i.
\end{equation}
After tensoring with $\Q$, the same identity gives generation of
$\CH^*(X)_{\Q}$ by exterior products from $S$ and $B$, since all the
correspondences act on the surface factor. On $S$ itself the identity
gives $3\CH_0(S)^0=0$, because the rational surfaces have trivial
degree-zero Chow group. Divisibility now implies $\CH_0(S)=\Z$.
On $X$ the group $\CH_0(X)$ is torsion-free by Roitman's theorem
since $q(X)=0$.

\subsection{The exponent in the Grothendieck group}

\begin{prop}\label{prop:exponent}
All torsion in $K_0(X)$ is killed by three and is countable.
\end{prop}
\begin{proof}
For the filtration $F^i$ by codimension of support on a smooth variety, the leading-cycle surjection
$\CH^i\to F^i/F^{i+1}$ sends a subvariety to its structure sheaf. Composing with the
leading Chern class multiplies by
$(-1)^{i-1}(i-1)!$ for $i>0$, by Riemann--Roch without denominators
\cite[\S15.3]{fulton}. In dimension four on our $X$ each of these
surjections is an isomorphism. This is immediate for $i=1,2$. For
$i=3$ the kernel is killed by two and \eqref{eq:kill} excludes such
torsion. For $i=4$ use torsion-freeness of $\CH_0(X)$. The rank
supplies the degree-zero piece.

Let $v\in K_0(X)$ be torsion. It has rank zero and all its Chern
classes are torsion by the rational Chern character. The line bundle
$\det v$ comes from $S$. Indeed, its restriction to every fiber $B$ is
torsion, hence trivial since $\Pic(B)$ is torsion-free. Apply the
see-saw principle to the projection onto $S$. Thus $c_1(v)^2=0$ by
torsion-freeness of $\CH_0(S)$. Writing $c_i=c_i(v)$, the first
three positive-degree terms in $c(3v)=c(v)^3$ are
\[
                   3c_1,\quad 3c_2+3c_1^2,\quad
                   3c_3+6c_1c_2+c_1^3 .
\]
All vanish by \eqref{eq:kill} and $c_1^2=0$. Hence $3v$ has rank zero and vanishing first
three Chern classes. The first two filtration tests give $3v\in F^3$. On the third graded
piece the test multiplies by two, which has zero kernel. Thus $3v\in F^4$, a torsion-free
group. This proves the exponent claim.

For countability, the algebraically trivial subgroup of each Chow
group is divisible and has bounded torsion exponent by \eqref{eq:kill}.
It is therefore torsion-free. The quotient by algebraic equivalence
is countable, since there are countably many Hilbert polynomials and
each projective Hilbert scheme has only finitely many connected
components. Chow torsion thus injects into a countable group in
every degree. Applying the finite filtration above proves countability
of the torsion subgroup of $K_0(X)$.
\end{proof}

\section{The admissible subcategory}\label{sec:extract}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Use Lee's exceptional sequence $L_1,\ldots,L_4$ of line bundles on $S$
and its right orthogonal $\A$ \cite[Theorem~3.2]{lee}. In this order
$\D(S)=\langle\A,L_1,\ldots,L_4\rangle$ and
$K_0(\A)\simeq(\Z/3)^5$. Hochschild homology is additive under
semiorthogonal decompositions \cite[Corollary~7.5]{kuz}.
By Hochschild--Kostant--Rosenberg, $\HH_*(S)$ has total dimension four
and is concentrated in degree zero, since $p_g=q=0$ and $b_2=2$.
Each exceptional summand contributes one dimension, leaving
$\HH_*(\A)=0$.

The exterior product semiorthogonal decomposition \cite[\S2]{sos} gives
\[
 \D(X)=\left\langle\R,\ 
               L_1\boxtimes\D(B),\ \ldots,\ L_4\boxtimes\D(B)\right\rangle
\]
with each of the last four blocks equivalent to $\D(B)$. The
K\"unneth formula on $S\times B$ gives
$\HH_*(X)\simeq \HH_*(B)^{\oplus4}$. Additivity now yields
$\HH_*(\R)=0$. On Grothendieck groups the decomposition gives
\begin{equation}\label{eq:split}
                  K_0(X)=K_0(\R)\oplus K_0(B)^{\oplus4}.
\end{equation}

The four exceptional classes form a basis of $K_0(S)_{\Q}$.
Rational exterior generation after \eqref{eq:factor} and the rational
Chern character imply that the last four summands of \eqref{eq:split}
generate $K_0(X)_{\Q}$. Thus $K_0(\R)$ is torsion.

On the K3 surface $B$ the successive quotients of the filtration of
$K_0(B)$ are $\Z$, $\Pic(B)$ and $\CH_0(B)$. Each is torsion-free
and finite modulo three, since $\Pic(B)$ is finitely generated and
the subgroup of degree-zero cycles is divisible. These two properties
pass to $K_0(B)$. It follows from \eqref{eq:split} that
\[
                     K_0(\R)=K_0(X)_{\Tor}.
\]
By Proposition~\ref{prop:exponent} this group is a countable vector
space over $\F_3$. Proposition~\ref{prop:psi} gives a surjection onto the
infinite vector space $U$ of Lemma~\ref{lem:large}. Each of the
four copies of $K_0(B)$ has finite image under this map. It follows
that $\Psi_k(K_0(\R))$, and hence $K_0(\R)$ itself, is infinite.
This proves \eqref{eq:main}. Finally
\[
 K_0(\A)\otimes K_0(B)\simeq (K_0(B)/3)^{\oplus5}
\]
is finite, proving the assertion about exterior products.
\end{proof}

\begin{cor}[Minimal dimension]\label{cor:min}
The least dimension of a smooth projective complex variety whose
derived category contains $\R$ as an admissible component is four.
\end{cor}
\begin{proof}
For any smooth projective complex variety $V$ of dimension at most three the subgroup
$K_0(V)[3]$ is finite. Divisor $3$-torsion is finite by the Picard variety and
N\'eron--Severi theorem. Codimension-two $3$-torsion is finite by the same torsion theorem
used in Lemma~\ref{lem:large}. For zero-cycles use Roitman. The topological filtration
gives these bounds for $K_0$ because the possible kernel in degree three is killed by two,
and the filtration surjections become isomorphisms after localization at three. An
admissible subcategory gives a direct summand on $K_0$. Thus $\R$ cannot be realized as an
admissible subcategory in dimension below four, or have a finite semiorthogonal
decomposition with all components admitting such realizations.
\end{proof}

\subsection{The rational \texorpdfstring{$K$}{K}-motive}
The rational $K$-motive of $\R$ vanishes. In fact \eqref{eq:factor}
gives rational exterior generation on $S\times V$ for every smooth
projective $V$ by the same blowup argument. Thus
$K_0(\A\boxtimes\D(V))_{\Q}=0$. Apply this with $V=B\times X$
and project the diagonal kernel of $X$ to the $\R$ block on the
output factor. Its class vanishes rationally. This is the identity
projector of the associated summand in rational $K$-motives, so that
summand is zero.

\section{Variation of the enhanced categories}\label{sec:variation}

Keep $D,B$ and the countable field $k_0$ of Section~\ref{sec:sp}
fixed. For each $t$ transcendental over $k_0$, choose a Lee collection
and denote the resulting objects by $S_t,X_t,\A_t,\R_t$. A
Grothendieck correspondence from $V$ to $W$ is a class in
$K_0(V\times W)$ acting by pullback, tensor product and proper
pushforward. All enhanced equivalences below are $\C$-linear.

\begin{thm}\label{th:variation}
Let $k$ be an algebraically closed subfield of $\C$ containing
$k_0$, with $t\notin k$. If $P$ is a smooth projective variety over
$k$, no pair of Grothendieck correspondences
\[
        X_t\longrightarrow P_{\C}\longrightarrow X_t
\]
can act by the identity on $K_0(\R_t)$, even if the kernels are defined
over $\C$. The same holds for finite sums of such factorizations.
In particular such a sum cannot agree modulo three with the projector
onto $\R_t$ in the group of kernels.

There is a set of parameters of cardinality $2^{\aleph_0}$ for which
the $\R_t$ are pairwise inequivalent as enhanced categories.
The surface categories $\A_t$ are also pairwise inequivalent on this
set, although each has Grothendieck group $(\Z/3)^5$.
\end{thm}

\begin{proof}
Enlarge $k$ as in Section~\ref{sec:sp}, keeping $t$ transcendental,
so that $\C$ is an algebraic closure of $k(t)$. For the specialization
attached to this enlarged field we claim
\begin{equation}\label{eq:vanish}
    \Psi_k\bigl(b_*z\bigr)=0
    \quad\text{for all } z\in K_0(P_\C)[3],\qquad
                    b\in K_0(P_\C\times X_t).
\end{equation}

\medskip
\noindent\emph{Descent of the input modulo three.}
Represent $z$ by a difference of vector bundles. The bundles and the finitely many
relations witnessing $3z=0$ by exact sequences and isomorphisms descend to a smooth
integral finite type parameter scheme over $k$ after spreading out and shrinking. Take a
$k$-point of that scheme, obtaining $z_0\in K_0(P)[3]$. The difference between $z$ and the
base change of $z_0$ belongs to $3K_0(P_\C)$. Here is a direct justification. On the base
change of the parameter space the two points can be joined by a chain of integral curves,
since the parameter scheme is geometrically integral. Normalize and complete each such
curve. The family class extends to a coherent $K$-class on the product with the completion
by localization. This product is smooth. Its action as a kernel takes the difference of the
two point sheaves to the difference of the two fiber classes. On a smooth complete curve a
degree-zero difference of points is divisible in $K_0$, by the rank and determinant
description and divisibility of the Jacobian. Applying the kernel proves the asserted
divisibility. The target $U$ is killed by three, so it suffices to prove \eqref{eq:vanish}
for $z_0$.

\medskip
\noindent\emph{Specialization of the correspondence.}
The kernel $b$ need not descend to $k$. Apply Lemma~\ref{lem:special} to the product of the
constant variety $P$ and the model of $X$. Multiplication by the pullback of $z_0$ commutes
with specialization since it extends as a perfect class. Proper projection also commutes.
Split the specialized coherent class into contributions on $P\times L$ and $P\times R$ by
the exact sequence in Proposition~\ref{prop:psi}. The second contribution is discarded.
Push the first contribution along $1_P\times\ell$. The result is a class on $P\times
Y\times B$, whose action on $z_0$ is killed by three in $K_0(Y\times B)$. Its additive
Chern operation $\theta$ is torsion and therefore vanishes in $U$. This proves
\eqref{eq:vanish} simultaneously for all sources and kernels.

The first map of each factorization in the statement sends
$K_0(\R_t)$ into $K_0(P_\C)[3]$. By \eqref{eq:vanish}, composing
the second map with $\Psi_k$ gives zero there. Yet
$\Psi_k(K_0(\R_t))$ is infinite by Section~\ref{sec:extract}.
This excludes the identity and any finite sum inducing the identity.
A difference of three times a kernel acts trivially on $K_0(\R_t)$,
which proves the assertion modulo three.

\medskip
\noindent\emph{Inequivalence.}
The inclusions and projections of our admissible components have
enhanced realizations by the mutation triangles through the exceptional
blocks, also after exterior product with $B$. Given an enhanced
equivalence between $\R_t$ and $\R_s$, compose it and its inverse with
these projections and inclusions. By derived Morita theory
\cite[Theorem~8.15]{toen} the resulting functors are represented by
perfect kernels on the products of the smooth projective ambient
varieties. Their composite acts by the identity on $K_0(\R_t)$.
This is impossible if $X_s$ is defined over $k$.

Choose the parameters from a transcendence basis of $\C/k_0$.
It has cardinality $2^{\aleph_0}$ since $k_0$ is countable.
For distinct $s,t$ take the algebraic closure of $k_0(s)$ in $\C$
as the initial field $k$. Then $X_s$ is defined over $k$ while
$t\notin k$. This proves the assertion for $\R_t$. An enhanced
equivalence between two of the $\A_t$ would induce one between their
idempotent-complete exterior products with $\D(B)$, proving the surface
assertion as well.
\end{proof}


\newpage
\begin{thebibliography}{99}
\bibitem{acv}
J.~D.~Achter, S.~Casalaina-Martin and C.~Vial,
\href{https://doi.org/10.1093/imrn/rnx178}{\emph{Parameter spaces for
algebraic equivalence}}, Int. Math. Res. Not. IMRN (2019), no.~6,
1863--1893.

\bibitem{ms}
T.~Alexandrou and S.~Schreieder,
\href{https://doi.org/10.1017/fms.2023.51}{\emph{On Bloch's map for
torsion cycles over non-closed fields}}, Forum Math. Sigma
\textbf{11} (2023), e53, 1--21.

\bibitem{diaz}
H.~A.~Diaz,
\href{https://doi.org/10.1090/jag/775}{\emph{Nondivisible cycles on
products of very general Abelian varieties}}, J. Algebraic Geom.
\textbf{30} (2021), 407--432.
\href{https://arxiv.org/abs/1806.09195v2}{arXiv:1806.09195v2}.

\bibitem{fulton}
W.~Fulton, \emph{Intersection Theory}, 2nd ed.,
Ergebnisse der Mathematik und ihrer Grenzgebiete, 3.~Folge,
vol.~2, Springer, Berlin, 1998.

\bibitem{kuz}
A.~Kuznetsov,
\emph{Hochschild homology and semiorthogonal decompositions},
\href{https://arxiv.org/abs/0904.4330}{arXiv:0904.4330}.

\bibitem{lee}
K.-S.~Lee, \emph{Derived categories of surfaces isogenous to a higher
product}, J. Algebra \textbf{441} (2015), 180--195.
\href{https://arxiv.org/abs/1303.0541v2}{arXiv:1303.0541v2}.

\bibitem{mat}
K.~Matsumoto, \emph{A criterion for phantomness of dg-categories},
\href{https://arxiv.org/abs/2603.28111}{arXiv:2603.28111}.

\bibitem{quillen}
D.~Quillen, \emph{Higher algebraic $K$-theory I}, in
\emph{Algebraic $K$-Theory I: Higher $K$-Theories},
Lecture Notes in Math., vol.~341, Springer, Berlin, 1973, 85--147.

\bibitem{roit}
A.~A.~Roitman,
\href{https://annals.math.princeton.edu/1980/111-3/p08}{\emph{The
torsion of the group of $0$-cycles modulo rational equivalence}},
Ann. of Math. (2) \textbf{111} (1980), 553--569.

\bibitem{sos}
P.~Sosna, \emph{Some remarks on phantom categories and motives},
\href{https://arxiv.org/abs/1511.07711v2}{arXiv:1511.07711v2}.

\bibitem{toen}
B.~To\"en, \emph{The homotopy theory of dg-categories and derived
Morita theory}, Invent. Math. \textbf{167} (2007), 615--667.
\href{https://arxiv.org/abs/math/0408337}{arXiv:math/0408337}.
\end{thebibliography}
\end{document}